\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\definecolor{ink}{HTML}{173E59}
\definecolor{sea}{HTML}{087971}
\definecolor{rust}{HTML}{A24622}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Forecast Selection and Cut-Independent Harmonic Measures for Iterated Exponentials},pdfauthor={Etsuo Kato}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathbb H}
\newcommand{\D}{\mathbb D}
\newcommand{\dd}{\mathrm d}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink}Forecast Selection and Cut-Independent\\[3pt]
Harmonic Measures for Iterated Exponentials\par}
\medskip Etsuo Kato\qquad 3 January 2027
\end{center}
\begin{abstract}
A reporting rule compares two consecutive Cauchy forecasts with a fixed reference. We characterize strict straddling by four conditions, including exclusion of simultaneous reports at adjacent states. Each position statistic equivariant under positive affine maps gives a quantile cut. We construct conformal changes of cut that preserve the fixed point and the real phase, extending the known median-cut law to every quantile. A one-sided circle test detects harmonic continuation across the identified edges. We prove uniqueness for bounded forecasts and exhibit the obstruction at the fixed point for unbounded ones.
\end{abstract}
\noindent{\small\textbf{Keywords.} Cauchy forecasts, harmonic measure, Abel equation, transmission conditions.\\
\textbf{MSC 2020.} 31A05, 39B12, 60E05.}
\section{Which states are reported?}
The logarithmic update of Cauchy forecasts leads to a question posed in \cite[\S8]{Bayes}. Can the forecast model select a phase cell and its continuation rule? We give a conditional answer. Once we specify the reference, the two scores and the direction of comparison, the reporting axioms determine a cell for each statistic. The resulting exit law is the same for all these cells. Harmonic continuation requires an additional local test.

Let $\lambda>1/e$, $F(z)=e^{\lambda z}$ and $G(z)=\Log(z)/\lambda$ on $\HH=\{z:\im z>0\}$, with the principal logarithm. The unique fixed point $L=a+id$ of $G$ in $\HH$ satisfies
\[
 \lambda L=\theta\cot\theta+i\theta,\qquad
 \lambda=\frac{\theta}{\sin\theta}e^{-\theta\cot\theta},\qquad 0<\theta<\pi.
\]
Indeed $\theta=\arg L=\lambda d$, and the right side for $\lambda$ increases from $1/e$ to infinity since $\theta(\log\lambda)'=(1-\theta\cot\theta)^2+\theta^2$.

Write $C_{x+iy}$ for the law of $x+yW$ with $W$ standard Cauchy. The common kernel for $C_z\mapsto C_{Gz}$ is known \cite[Theorem 6.1, Corollary 6.3 and \S7.3]{Bayes}. On input $x>0$ return $\log(x)/\lambda$, and for $x<0$ draw from $C_{(\log|x|+i\pi)/\lambda}$. The value at zero is immaterial. For a bounded continuous test $f$, its Poisson integral composed with $G$ is bounded harmonic with precisely these conditional expectations as boundary values almost everywhere. Poisson uniqueness proves the update. For deterministic Cauchy preservation see \cite{Letac}.

Positive affine equivariance forces a position statistic on $C_z$ to equal $q_c(z)=\re z+c\im z$, where $c$ is its value on $C_i$. This is quantile $\frac12+\pi^{-1}\arctan c$. Reflection equivariance forces $c=0$. Extend $q_c$ linearly to the plane and put $b_c=q_c(L)$, $s_c=q_c-b_c$.

A rule $R\subseteq\R^2$ \emph{reports} $z\in\HH$ exactly when $(s_c(Gz),s_c(z))\in R$. Near $L$ we have $Fz\in\HH$ and $G(Fz)=z$. Thus the two reports at $z$ and $Fz$ share one score.
\newpage
\begin{thm}\label{selection}
Fix $c\in\R$. A nonempty rule $R$ is the strict straddling rule
\[
 R=\{(\ell,m):\ell<0<m\}
\]
if and only if it satisfies the following four conditions.
\begin{enumerate}\setlength\itemsep{1pt}
\item[(i)] $R$ is open.
\item[(ii)] $\kappa R=R$ for every $\kappa>0$.
\item[(iii)] If $(\ell,m)\in R$, then $(\ell',m')\in R$ whenever $\ell'\le\ell$ and $m'\ge m$.
\item[(iv)] There is a neighborhood $V\subset\HH$ of $L$ with $F(V)\subset\HH$ such that for every $z\in V$ the states $z$ and $Fz$ are not both reported.
\end{enumerate}
\end{thm}
\begin{proof}
For any target $\ell<0<m$, scale one allowed pair towards zero until its first entry exceeds $\ell$ and its second is below $m$. Apply (iii). To exclude further pairs, put $v=c-i$. Then
\[
 q_c(v)=0,\qquad q_c(\lambda L v)=(1+c^2)\lambda d>0,\qquad
 q_c(v/(\lambda L))=-\frac{(1+c^2)\lambda d}{|\lambda L|^2}<0.
\]
Fix $z_*=L+tv$ for sufficiently small $t>0$. By differentiation at $L$, there exists $\eta>0$ such that $s_c(Gz)<-\eta$ and $s_c(Fz)>\eta$ throughout a neighborhood of $z_*$ contained in $V$.

If an allowed pair has $\ell>0$, take $z=z_*+\varepsilon$ with $\varepsilon>0$ small. Then $z$ is reported by strict straddling. Scaling the pair by $\varepsilon/\ell$ gives $(\varepsilon,\varepsilon m/\ell)$ with second entry below $\eta$, so (iii) reports $Fz$ too. If $m<0$, take $z=z_*-\varepsilon$. Now $Fz$ is reported by strict straddling, and scaling by $\varepsilon/|m|$ gives a first entry above $-\eta$ and second entry $-\varepsilon$, so $z$ is reported too. Both contradict (iv). Openness excludes the axes. Conversely, straddling requires opposite signs of the shared score for simultaneous reports, and (i)--(iii) are immediate.
\end{proof}
Each condition matters. Dropping (i), (ii), (iii) or (iv), respectively, permits the alternatives
\[
 \{\ell\le0<m\},\qquad \{\ell<-1,\ m>1\},\qquad
 \{\ell<0<m<-\ell\},\qquad \R^2 .
\]
\section{Quantile cuts and the exit law}
\subsection{Geometry of the reporting set}
Write $\gamma_c(t)=b_c-ct+it$ for $0\le t\le d$. The segment $\gamma_c$, its image $F\gamma_c$ and $[b_c,F(b_c)]$ bound a Jordan domain $D_c$. Indeed $F(x)>x$ for real $x$ since $(\log x)/x\le1/e$ for $x>0$, and $F$ is injective on $0\le\im z\le d$ since $\lambda d=\theta<\pi$. Extending the line to $t>0$ gives
\begin{equation}\label{der}
\begin{aligned}
 \frac{\dd}{\dd t}q_c(F(\gamma_c(t)))&=-\lambda(1+c^2)e^{\lambda(b_c-ct)}\sin(\lambda t),\\
 \frac{\dd}{\dd t}q_c(G(\gamma_c(t)))&=\frac{(1+c^2)t}{\lambda|\gamma_c(t)|^2}.
\end{aligned}
\end{equation}
The first derivative is negative up to $d$, so the image arc stays strictly to the right of the line until $L$.

We claim that
\begin{equation}\label{cell}
 D_c=\{z\in\HH:q_c(z)>b_c,\ q_c(Gz)<b_c\}.
\end{equation}
In polar coordinates the right side requires $0<\phi<\pi$ and
\[
 0<r<e^{\lambda b_c-c\phi},\qquad r(\cos\phi+c\sin\phi)>b_c.
\]
On the outer curve $F(\gamma_c(\phi/\lambda))$, the first formula in \eqref{der} shows that $q_c$ decreases from $F(b_c)$ to $-e^{\lambda b_c-c\pi}$, crossing $b_c$ at $\theta$. On the straight line the second formula shows that $q_c\circ G$ crosses $b_c$ only at $d$. Thus any boundary in $\HH$ lies on the two specified arcs. Positive real boundary points must lie in $[b_c,F(b_c)]$. Negative ones require $b_c<0$ and $x\ge b_c$, and indeed $-e^{\lambda b_c-c\pi}<b_c$ puts $(b_c,0)$ inside the radial bound. Zero can occur only if $b_c\le0$. The set is bounded and contains points just above the positive part of the open base. Each component of the complement of the Jordan curve is wholly included or wholly excluded. Boundedness excludes the exterior, openness then excludes the curve, and nonemptiness gives the interior.

\subhead{Adjacent exclusion and returns}
The rule need not select a single point on a $G$-orbit. For example, take $\lambda=\pi/2$, so $L=i$ and $G'(L)=-2i/\pi$. With $c=0$, $D_0$ is the open first-quadrant unit disk. For $z=i+\varepsilon(1-i)$,
\[
 G^4z=i+(2/\pi)^4\varepsilon(1-i)+O(\varepsilon^2).
\]
Both points lie in $D_0$ for all sufficiently small $\varepsilon>0$. The same argument works for any fixed finite list of iterates $G^{4k}$ by taking $\varepsilon$ sufficiently small.

\subsection{The seam and the real phase}
Delete $L$ from $\overline D_c$ and form the bordered surface $S_c^*$ by identifying only
\begin{equation}\label{seam}
 \gamma_c(t)\sim F(\gamma_c(t)),\qquad 0\le t<d.
\end{equation}
The two interior points in the return example remain distinct. On the open seam use the identity on the straight side and the local inverse $G$ on the image side. These charts join opposite sides of the line. At $[b_c]$ they give a half-disk chart since $F$ preserves the real line locally and $F'(b_c)>0$.

The real boundary is a circle. Every real equivalence class under $x\sim F(x)$ meets $[\xi,F(\xi))$ exactly once for every real $\xi$. From below $\xi$ apply $F$, and from at least $F(\xi)>0$ apply the real inverse. Monotonicity prevents overshoot and infinite iteration before entry would yield a fixed point. In particular, for $\xi=0$ the inverse sends $x\ge1$ to a nonnegative value. This gives a common circle $J=[0,1]/(0\sim1)$. The labeling is continuous since locally one can move into the open base by a fixed iterate, with the two endpoint values identified at each switch. It is therefore a homeomorphism.

By \cite[\S\S3.1--3.2]{Abel} and \cite[Lemma 7.3 and \S7.3]{Bayes}, $S_0^*$ has a punctured disk end. A \emph{filling} adjoins its missing center, called the apex $o_c$ for cut $c$. We establish existence for all cuts before using the filled surfaces.
\subsection{Changing the cut}
\subhead{Construction of the filling}
Take $c<c'$ in a compact parameter interval. For sufficiently small $c'-c$, uniformly on that interval,
\[
 b_{c'}<F(b_c),\qquad
 q_{c'}(F(\gamma_\sigma(t)))>b_{c'}\quad(c\le\sigma\le c',\ 0\le t<d).
\]
The first inequality follows by compactness. For the second, divide the difference by $d-t$. The quotient extends jointly continuously since every arc ends at $L$. On $\sigma=c'$ it is positive by \eqref{der}, including the limit $\lambda(1+c'^2)e^{\lambda a}\sin\theta$ at $d$. Compactness gives the claim.

Let $T$ be the closed triangle between the cuts and $M$ the closed Jordan region between $\gamma_{c'}$ and $F\gamma_c$ above their real base. Then
\begin{equation}\label{split}
 \overline D_c=T\cup M,\qquad \overline D_{c'}=M\cup F(T).
\end{equation}
The region $M$ lies to the right of the new line and meets $T$ exactly along $\gamma_{c'}$. Adding the positively oriented boundaries of $T$ and $M$ cancels $\gamma_{c'}$ and leaves the boundary of $D_c$. For the second identity, $F(T)$ lies strictly to the right of the new line except at $L$, and its curved edges meet only at $L$ by injectivity. Adding the positively oriented boundaries of $M$ and $F(T)$ cancels $F\gamma_c$ since $F$ preserves orientation and maps the base increasingly. The remaining curve bounds $D_{c'}$. In each case, winding numbers off the curves show that the sum of the two interior indicators equals the indicator of the target domain. Thus the interiors are disjoint and taking closures gives \eqref{split}. The second pair of bases meets only at $F(b_c)$, so $M\cap F(T)=F\gamma_c$. See Figure~\ref{fig:cuts}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=2.55, line join=round, font=\small]
\fill[sea!17] (0,0)--(.38,0)--(0,1)--cycle;
\fill[ink!11] (.38,0)--(1,0)--plot[domain=0:90,samples=60,variable=\t] ({cos(\t)},{sin(\t)})--cycle;
\fill[rust!16] (1,0)--({exp(.38*pi/2)},0)--plot[domain=0:90,samples=60,variable=\t] ({exp(.38*(pi/2-rad(\t)))*cos(\t)},{exp(.38*(pi/2-rad(\t)))*sin(\t)}) -- plot[domain=90:0,samples=60,variable=\t] ({cos(\t)},{sin(\t)})--cycle;
\draw[thick,sea] (0,0)--(0,1) node[midway,left,black] {$\gamma_c$} --(.38,0);
\draw[thick,ink] plot[domain=0:90,samples=60,variable=\t] ({cos(\t)},{sin(\t)});
\draw[thick,rust] plot[domain=0:90,samples=60,variable=\t] ({exp(.38*(pi/2-rad(\t)))*cos(\t)},{exp(.38*(pi/2-rad(\t)))*sin(\t)});
\draw (0,0) node[below] {$b_c$}--(.38,0) node[below] {$b_{c'}$}--(1,0) node[below] {$F(b_c)$}--({exp(.38*pi/2)},0) node[below] {$F(b_{c'})$};
\node[above left] at (0,1) {$L$};
\node at (.14,.22) {$T$}; \node at (.57,.39) {$M$}; \node at (1.29,.29) {$F(T)$};
\draw[thin] (.19,.5)--(.34,.67) node[above] {$\gamma_{c'}$};
\draw[thin] (.8,.6)--(1.03,1.10) node[above] {$F\gamma_c$};
\draw[thin] ({exp(.38*(pi/2-.39))*cos(deg(.39))},{exp(.38*(pi/2-.39))*sin(deg(.39))})--(1.66,.83) node[above] {$F\gamma_{c'}$};
\end{tikzpicture}

\caption{For $\lambda=\pi/2$, $c=0$ and $c'=0.38$, the left and middle regions form $\overline D_c=T\cup M$. The middle and right regions form $\overline D_{c'}=M\cup F(T)$, as in \eqref{split}.}
\label{fig:cuts}
\end{figure}

Use the identity on $M$ and $F$ on $T$, followed by the new quotient map. The formulas agree on $\gamma_{c'}$ after gluing, and the old paired points have identical images. The inverse uses the identity on $M$ and $G$ on $F(T)$. Pasting gives a homeomorphism on the punctured surfaces, carrying the end to the end. In seam charts each local expression is the identity, $F$ or $G$, so the map is conformal. Finite subdivision and inversion now transport the punctured disk chart from cut zero to every cut. Adjoin the center to obtain $S_c$. Any two such fillings agree conformally by removability applied to the chart transition and its inverse.
\begin{thm}\label{cut}
The filled surfaces $S_c$ are conformally equivalent by maps preserving the apex and the boundary label in $J$. Harmonic measure from $o_c$, pushed to $J$, is independent of $c$.
\end{thm}
\begin{proof}
The constructed maps extend across the apex by removability. Each moves real points only within their real class. Pulling back the Dirichlet solution for every continuous function on $J$ therefore preserves its value at the apex.
\end{proof}

\subsection{Reading the Abel scale}
Let $A$ be the increasing Kneser Abel coordinate for $F$, normalized by $A(1)=0$ after real continuation \cite[Theorem C and \S7.2]{Abel}. For the original iteration problem see \cite{Kneser}. The median-cut law is due to \cite[Theorems 7.4 and 7.6]{Bayes}. In disk coordinates centered at the apex, the real boundary angle is given up to rotation by $\exp(2\pi i A(x))$. The identity $A(F(x))=A(x)+1$ preserves this angle even when $1$ lies outside the chosen base. Since harmonic measure at the center is uniform in angle and $A(0)=-1$, Theorem~\ref{cut} implies that at every cut the representative $X\in[0,1)$ satisfies
\begin{equation}\label{phase}
 \mathbb P(X\le x)=A(x)-A(0)=1+A(x),\qquad 0\le x\le1 .
\end{equation}
Uniformity concerns the Abel angle, whereas $J$ merely labels the real classes.

\newpage
\section{A local test for harmonic continuation}
For background on mean value criteria see \cite{Kuz}. Caffarelli, Soria-Carro and Stinga \cite{CSS} use the mean value property in studying transmission across $C^{1,\alpha}$ interfaces. Here harmonicity on both sides is given. The question is whether circles centered on just one side detect a mismatch of traces or normal derivatives.
\subsection{A circle test at the seam}
Let $u$ be real harmonic in $D_c$, continuous up to each open edge. In the seam chart use a rigid motion to make the line $x=0$ with the straight-cut side at $x>0$. Write $u_+=u$ on the right and $u_-=u\circ F$ on the left, suppressing the rigid motion. Let $U$ equal the respective functions on the two sides. Its values on the line do not affect the circle integrals.
\begin{prop}\label{test}
Fix $0\le\delta<1$ and let $\Theta$ be uniform on $[0,2\pi)$. Suppose on every compact subarc of the open seam, uniformly in its points $p$,
\begin{equation}\label{mean}
 \mathbb E U(p+\delta r+r e^{i\Theta})-u_+(p+\delta r)=o(r)
 \qquad(r\downarrow0),
\end{equation}
where the displacement $\delta r$ is along the positive normal. At $\delta=0$ use the right trace $u_+(p)$ at the center. Then the traces agree and $U$ with this trace is harmonic across the seam. Conversely a harmonic extension gives zero defect for all sufficiently small $r$ on each such subarc.
\end{prop}
\begin{proof}
The crossing probability is $\arccos(\delta)/\pi>0$. By continuity the limiting defect is this probability times $u_-(p)-u_+(p)$, so the traces agree. First assume $C^1$ regularity up to the line on each side. Tangential derivatives agree. Subtract the right affine approximation at $p$, whose defect vanishes. The remaining defect is
\[
 r\,K(\delta)\bigl(\partial_x u_{-}(p) - \partial_x u_{+}(p)\bigr)+o(r),
\]
where
\[
 K(\delta)=\frac{1}{2\pi}\int_{\cos t<-\delta}(\delta+\cos t)\,\dd t
 =\frac{\delta\arccos\delta-\sqrt{1-\delta^2}}{\pi}<0
\]
and the integral runs over one period. The integrand is negative on the integration set, which has positive length for $\delta<1$. Thus normal derivatives agree as well. Green's identity cancels the two interface terms, proving distributional harmonicity and hence harmonicity.

For continuous traces, mollify tangentially on a shorter subarc with a compactly supported smooth approximate identity. Convolution preserves the uniform $o(r)$ bound on the defect. Differentiating the kernel extends the first two tangential derivatives continuously to the line on each side. Harmonicity does the same for the second normal derivative. Integrating from a parallel interior line extends the first normal derivative continuously. Apply the $C^1$ case and pass to the locally uniform limit using the common trace. The converse is the circle mean property.
\end{proof}
At $\delta=0$ the crossing probability is $1/2$ and $K(0)=-1/\pi$. At $\delta=1/2$ we get $K(1/2)=1/6-\sqrt3/(2\pi)$. The example $U(x+iy)=|x|$ has defect $-2rK(\delta)$, so $O(r)$ does not suffice.
\newpage
\subsection{Uniqueness and the role of the apex}
\begin{cor}\label{unique}
Fix $0\le\delta<1$. Let $g\in C([b_c,F(b_c)],\R)$ satisfy $g(b_c)=g(F(b_c))$. Among the functions of Proposition~\ref{test} there is exactly one bounded $u$ satisfying \eqref{mean} and extending continuously to the closed real base with values $g$.
\end{cor}
\begin{proof}
The test gives a harmonic function on the interior of $S_c^*$. Boundedness near the apex removes its isolated singularity. The endpoint condition and continuity at both corners give continuous data on the boundary circle. Uniqueness follows by the maximum principle. Conversely the Poisson solution on the filled disk pulls back to a bounded solution satisfying the test.
\end{proof}
\subhead{A counterexample}
Let $\Psi_c:S_c\to\overline{\D}$ be a disk coordinate with $\Psi_c(o_c)=0$, and let $\pi_c$ denote the quotient map. On $D_c$ the function
\[
 u(z)=-\log|\Psi_c(\pi_c(z))|
\]
has zero real boundary values, including at the corners, and extends harmonically across the open seam. It satisfies \eqref{mean} but diverges at the apex. Thus bounded boundary data alone admit both this solution and zero. For an expectation of a bounded payoff the required bound is automatic.

\subhead{Local versus global agreement}
Let $Q_z$ be probability laws on $J$ for $z\in\HH$, weakly continuous at $L$. If $Q_z=Q_{Gz}$ throughout $\HH$, then $Q_z=Q_L$ everywhere. Indeed $G(\HH)$ is the proper strip $0<\im z<\pi/\lambda$. After conjugating $L$ to zero in the disk, Schwarz's lemma bounds the modulus ratio strictly below one on each compact centered subdisk, so $G^nz\to L$. The seam condition in \eqref{seam} avoids this global constraint.

\medskip\noindent{\small\textbf{AI use disclosure.} OpenAI ChatGPT (GPT-6.3 Astra), including the use of Codex, was used throughout the initial research and manuscript preparation to develop and verify the mathematical arguments, draft and revise the text, prepare the figure and check the typesetting. Anthropic Claude Opus 5.6 reviewed successive drafts, identified the missing boundedness assumption, clarified the distinction between adjacent exclusion and orbit selection, and checked the notation and formatting.}

\end{document}